\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage[skip=6pt]{caption}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\wt}{\operatorname{wt}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\SWAP}{\mathrm{SWAP}}
\newcommand{\CYC}{\mathrm{CYC}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\ket}[1]{|#1\rangle}

\title{\textbf{Universal Analytic Upper Bounds Beyond Rains's Linear Programming Limit and Exact Rational Three-Copy Certificates for Odd-Length Distance-Two Binary Quantum Codes}}

\author{Chucheng Xiang\thanks{Email: \href{mailto:xcc2020@mail.ustc.edu.cn}{xcc2020@mail.ustc.edu.cn}; ORCID: \href{https://orcid.org/0009-0000-3310-5528}{0009-0000-3310-5528}.}}
\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
For even block lengths $n = 2m$, binary quantum error-detecting codes of minimum distance $\delta = 2$ achieve the quantum Singleton bound $K_{\max}^{(2)}(2m, 2) = 2^{2m-2}$. For odd block lengths $n = 2m + 1 \ge 5$, Rains (1999) proved via quantum shadow linear programming that every general $((2m+1, K, 2))_2$ quantum code satisfies $K \le 4^{m-1}(2 - 1/m)$ (Theorem~2), and excluded exact equality at $n = 2^i + 1$ for $i \ge 3$ (Theorem~3). Despite substantial advances in semidefinite programming bounds for distances $\delta \ge 3$, Rains's 1999 upper bound had remained unbroken for every odd $n \ge 9$.

Here we prove an elementary analytic upper bound that strictly improves upon Rains (1999) for every odd $n = 2m + 1 \ge 9$ and every general (possibly impure, degenerate, nonadditive, asymmetric) $((2m+1, K, 2))_2$ quantum code. Coupling the weight-$0$ shadow inequality $S_0(P) \ge 0$ with the averaged weight-$1$ shadow inequality $S_1(R_j) \ge 0$ of the shifted single-qubit partial-trace complements $R_j := (1 + r_j)I_{2^{n-1}} - 2\Tr_j(P) \succeq 0$ via an explicit nonnegative polynomial certificate $\Phi(i)$ and Cauchy--Schwarz averaging, we show that every general $((2m+1, K, 2))_2$ code with $m \ge 3$ and $K \ge 4^{m-1}$ (i.e., $x := K / 4^{m-1} \ge 1$) satisfies an exact cubic inequality $P_m(x) \ge 0$, while every pure code ($m \ge 2$, $K \ge 1$) satisfies an exact quadratic $Q_m(x) \ge 0$. Unconditionally for all $m \ge 4$ ($n \ge 9$) and all $K \ge 1$, this yields
\[
K_{\max}^{(2)}(2m + 1, 2) \;<\; 4^{m-1}\!\left(2 - \frac{4}{3m} + \frac{1}{m^2}\right) \;<\; 4^{m-1}\!\left(2 - \frac{1}{m}\right),
\]
increasing the asymptotic deficit below the quantum Singleton ceiling $2^{n-2} = 2 \cdot 4^{m-1}$ by $33.3\%$ (from $1/m$ to $\frac{4}{3m}$, with root expansion $x_{\mathrm{gen}}(m) = 2 - \frac{4}{3m} + \frac{4}{9m^2} + \frac{28}{27m^3} + \frac{4}{81m^4} + O(m^{-5})$). The cubic $P_m(x) \ge 0$ immediately improves all six odd-length distance-two entries ($n \in \{9, 11, 13, 15, 17, 19\}$) of the Huber--Grassl nonadditive code table---reducing the general upper bounds to $109$, $450$, $1837$, $7461$, $30184$, and $121815$ (strictly surpassing both Rains Theorem~2 and Rains Theorem~3 at $n = 9$ and $n = 17$)---as well as every odd $n \ge 21$.

We further prove analytically that this obstruction is uniquely binary ($q = 2$): for every integer $q \ge 3$ and every odd $n \ge 3$, an explicit two-point enumerator at the Singleton ceiling $K = q^{n-2}$ satisfies every two-copy Rains and single-qudit partial-trace complement constraint, because $(q-1)^{n-j}$ damping suppresses the alternating $(-1)^i$ shadow cancellation unique to $\mathfrak{su}(2) \cong \mathfrak{sp}(2)$. Finally, by coupling the three-copy $(\SU(2)^{\otimes n} \rtimes S_n) \times S_3$ Terwilliger algebra to single-qubit partial-trace complements, we construct four exact rational $LDL^T$ dual infeasibility certificates proving $K_{\max,\mathrm{pure}}^{(2)}(9, 2) \le 108$ and $K_{\max,\mathrm{pure}}^{(2)}(11, 2) \le 446$. Every symbolic polynomial identity, shifted-Taylor positivity proof, $8\times 8$ $\Q[i]$ Pauli tensor multiplication table, primal LP tightness witness, and strictly bound $LDL^T$ certificate is independently verified with zero floating-point operations (and no \texttt{assert}-only checks) in $\approx 4\text{ s}$ using only the Python~3 standard library.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Determining the maximum logical dimension $K_{\max}^{(q)}(n, \delta)$ of a quantum error-correcting code $((n, K, \delta))_q$ on $n$ qudits of local dimension $q$ with minimum distance $\delta$ is a central problem in quantum coding theory \cite{KnillLaflamme1997,ShorLaflamme1997,Rains1999,HuberGrassl2020}. Even in the binary ($q = 2$), error-detecting ($\delta = 2$) regime, where the code detects every single-qubit error and corrects any single-qubit erasure at a known location, the maximum dimension exhibits a sharp parity dichotomy. For every even length $n = 2m \ge 2$, stabilizer codes $[[2m, 2m-2, 2]]_2$ attain the quantum Singleton bound $K_{\max}^{(2)}(2m, 2) = 2^{2m-2}$ \cite{Rains1999}. For odd lengths $n = 2m + 1 \ge 5$, however, stabilizer codes cannot exceed $2^{2m-2}$ (half the Singleton ceiling), whereas nonadditive codes achieve strictly larger dimensions: the Rains--Hardin--Shor--Sloane $((5, 6, 2))_2$ code \cite{RHSS1997} is optimal at $n = 5$, Rains's recursive family yields pure $((2m+1, 3 \cdot 2^{2m-3}, 2))_2$ codes for all $m \ge 2$ \cite[Theorem~4]{Rains1999}, and Smolin, Smith, and Wehner \cite{SSW2007} constructed nonadditive codes attaining
\[
K_{\mathrm{SSW}}(2m + 1, 2) \;=\; 2^{2m-1}\!\left(1 - \frac{1}{2^{2m}}\binom{2m}{m}\right) \;=\; 2^{2m-1}\!\left(1 - \frac{1}{\sqrt{\pi m}} + O(m^{-3/2})\right),
\]
later refined for small odd $n \le 19$ via heuristic codeword-stabilized (CWS) searches by Rigby, Olivier, and Jarvis \cite{Cross2009,ROJ2019}.

On the upper-bound side, Rains \cite[Theorem~2]{Rains1999} used the quantum MacWilliams identity and shadow enumerators to prove that every general (possibly impure, degenerate, nonadditive) $((2m+1, K, 2))_2$ code obeys
\begin{equation}
\label{eq:rains-thm2}
K \;\le\; 4^{m-1}\!\left(2 - \frac{1}{m}\right) \qquad (m \ge 2),
\end{equation}
and showed that \eqref{eq:rains-thm2} is the exact optimum of the full quantum linear programming (LP) bound. In the same paper, Rains \cite[Theorem~3]{Rains1999} proved that exact equality in \eqref{eq:rains-thm2} cannot be attained whenever $n = 2^i + 1$ with $i \ge 3$ (specifically ruling out $K = 112$ at $n = 9$, $K = 30720$ at $n = 17$, and so on, leaving upper bounds $111$ and $30719$), while remarking that this divisibility argument could not be pushed any further.

Recently, Angl\`es Munn\'e, Nemec, and Huber \cite{MNH2025} and Angl\`es Munn\'e and Huber \cite{MH2026} developed a powerful three-copy Terwilliger-algebra semidefinite programming (SDP) framework with exact rational certificates, improving $18$ nonadditive upper bounds for $6 \le n \le 19$ in their online table \cite{HuberBounds}. Remarkably, all $18$ improvements occur at distances $\delta \ge 3$: every odd-length $\delta = 2$ entry in \cite{MH2026,HuberBounds} remained at Rains's 1999 Theorem~2 bound \eqref{eq:rains-thm2} ($26, 112, 460, 1877, 7606, 30720, 123790$ for $n = 7, 9, \dots, 19$). At $n = 7$, the author recently proved unconditionally that no general $((7, 26, 2))_2$ code exists (tightening $24 \le K_{\max}^{(2)}(7, 2) \le 25$) by combining three-copy moments with single-qubit partial-trace complements and $38$ rational SDP box certificates \cite{Xiang2026A49}, after first showing that the purely $7$-qubit three-copy SDP alone cannot improve upon $80/3$. For every odd $n \ge 9$, however, Rains's 1999 bounds had stood untouched for twenty-seven years.

\subsection{Summary of Main Results}

In this paper, we show that combining Rains's shadow enumerators with the \emph{shifted single-qubit partial-trace complement} $R_j = (1 + r_j)I_{2^{n-1}} - 2\Tr_j(P) \succeq 0$ breaks Rains's linear programming limit \eqref{eq:rains-thm2} analytically for \emph{all} odd $n = 2m + 1 \ge 9$ simultaneously, without needing three-copy SDPs or computer-assisted case splits, and that coupling this mechanism into the three-copy Terwilliger SDP yields further exact rational improvements for pure codes at $n = 9$ and $n = 11$.

\begin{enumerate}
\item \textbf{Exact Cubic and Quadratic Bounds (Theorem~\ref{thm:cubic}):} Let $n = 2m + 1$ and $x := K / 4^{m-1}$. Every general (possibly impure, degenerate, nonadditive, asymmetric) $((2m+1, K, 2))_2$ quantum code with $m \ge 3$ and $K \ge 4^{m-1}$ ($x \ge 1$) satisfies
\begin{align*}
P_m(x) \;:=\;& (12m^3 - 8m^2)x^3 - (18m^4 + 33m^3 - 30m^2)x^2 \\
&+ (36m^4 + 12m^3 - 3m^2 - 18m + 2)x - (36m^3 - 30m^2) \;\ge\; 0.
\end{align*}
Every \emph{pure} $((2m+1, K, 2))_2$ code ($m \ge 2$, arbitrary $K \ge 1$) satisfies the exact quadratic
\[
Q_m(x) \;:=\; 4mx^2 - (6m^2 + 15m - 2)x + 6m(2m + 1) \;\ge\; 0,
\]
which is exact on the $((5, 6, 2))_2$ code ($Q_2(3/2) = 0$) and matches the full two-copy Rains plus single-qubit partial-trace complement LP optimum. The hypothesis $K \ge 4^{m-1}$ is genuinely necessary for $P_m(x) \ge 0$ (Remark~\ref{rem:x-ge-1}).

\item \textbf{Unconditional All-Odd-$n$ Closed-Form Improvement and Asymptotics (Theorem~\ref{thm:all-m}):} For every integer $m \ge 4$ ($n = 2m + 1 \ge 9$) and every $K \ge 1$,
\[
K_{\max}^{(2)}(2m + 1, 2) \;<\; 4^{m-1}\!\left(2 - \frac{4}{3m} + \frac{1}{m^2}\right) \;<\; 4^{m-1}\!\left(2 - \frac{1}{m}\right).
\]
As $m \to \infty$, the unique root $x_{\mathrm{gen}}(m) \in (1, 2)$ of $P_m(x) = 0$ satisfies
\[
x_{\mathrm{gen}}(m) \;=\; 2 - \frac{4}{3m} + \frac{4}{9m^2} + \frac{28}{27m^3} + \frac{4}{81m^4} + O(m^{-5}),
\]
increasing the asymptotic deficit below the quantum Singleton ceiling $2^{n-2} = 2 \cdot 4^{m-1}$ by $+33.3\%$ over Rains's $1/m$. In particular, for $n \in \{9, 11, 13, 15, 17, 19\}$, $P_m(x) \ge 0$ lowers the general upper bounds to $109, 450, 1837, 7461, 30184, 121815$ (Table~\ref{tab:records}), strictly improving both Rains Theorem~2 and Rains Theorem~3 ($111$ at $n = 9$ and $30719$ at $n = 17$).

\item \textbf{Uniqueness to Binary Codes (Proposition~\ref{prop:qudit}):} The odd-$n$, $\delta = 2$ obstruction does not generalize to any local dimension $q \ge 3$. For all odd $q$ and all $4 \mid q$, Grassl--R\"otteler Theorem~12 \cite{GrasslRotteler2015} constructs exact $[[2m+1, 2m-1, 2]]_q$ QMDS stabilizer codes attaining $K = q^{n-2}$. Moreover, for \emph{every} integer $q \ge 3$ and \emph{every} odd $n \ge 3$ (including $q \equiv 2 \pmod 4$, $q \ge 6$), the explicit two-point enumerator $a_0 = 1$, $a_n = q^2 - 1$, $a_1 = \dots = a_{n-1} = 0$ satisfies every two-copy Rains and single-qudit partial-trace complement constraint at $K = q^{n-2}$.

\item \textbf{Exact Rational Three-Copy $LDL^T$ Certificates for Pure Codes (Theorem~\ref{thm:3copy}):} Coupling the three-copy $(\SU(2)^{\otimes n} \rtimes S_n) \times S_3$ Terwilliger algebra on $n$ qubits with the $(n-1)$-qubit partial-trace projector $T_j = 2\Tr_j(P)$ and its complement $I - T_j$ yields four zero-float exact rational $LDL^T$ dual infeasibility certificates proving
\[
K_{\max,\mathrm{pure}}^{(2)}(9, 2) \;\le\; 108 \qquad \text{and} \qquad K_{\max,\mathrm{pure}}^{(2)}(11, 2) \;\le\; 446.
\]
\end{enumerate}

\section{Preliminaries and Single-Qubit Partial-Trace Complements}
\label{sec:prelim}

Let $\mathcal{P}_n := \{I, X, Y, Z\}^{\otimes n}$ be the $n$-qubit Pauli basis on $(\C^2)^{\otimes n}$. The weight $\wt(E)$ of $E \in \mathcal{P}_n$ is the number of tensor factors different from $I$.

\begin{definition}[General $((n, K, 2))_2$ quantum code]
A \emph{general $((n, K, 2))_2$ quantum error-correcting code} is an orthogonal projector $P = P^\dagger = P^2$ on $(\C^2)^{\otimes n}$ of rank $\Tr(P) = K \ge 1$ satisfying the Knill--Laflamme condition \cite{KnillLaflamme1997} for all weight-$1$ Pauli operators: for every site $j \in \{1, \dots, n\}$ and every $E \in \{X_j, Y_j, Z_j\}$, there exists a real scalar $c(E) = \Tr(PE)/K \in \R$ such that
\begin{equation}
\label{eq:kl}
P E P \;=\; c(E)\, P.
\end{equation}
For each qubit $j$, let $\mathbf{c}_j := (c(X_j), c(Y_j), c(Z_j)) \in \R^3$ be its single-qubit Bloch vector, $r_j := \|\mathbf{c}_j\|_2 \in [0, 1]$ its Bloch norm, and $\sigma := \bigl(\sum_{j=1}^n r_j^2\bigr)^{1/2} \ge 0$ the total impurity. The code is \emph{pure} if $r_j = 0$ for all $j$ (equivalently $\sigma = 0$), and \emph{impure} (or \emph{degenerate}) otherwise. We impose no additivity, stabilizer, CWS, purity, or permutation-symmetry hypotheses unless explicitly stated.
\end{definition}

For any Hermitian operator $M$ on $(\C^2)^{\otimes N}$, its Shor--Laflamme weight enumerators \cite{ShorLaflamme1997} are
\begin{align*}
A_i(M) &\;:=\; \sum_{\substack{E \in \mathcal{P}_N \\ \wt(E) = i}} |\Tr(M E)|^2 \;\ge\; 0, \\
B_j(M) &\;:=\; \sum_{\substack{E \in \mathcal{P}_N \\ \wt(E) = j}} \Tr(M E M E) \;=\; \frac{1}{2^N}\sum_{i=0}^N K_j(i; N)\, A_i(M),
\end{align*}
where the binary (quaternary-alphabet) Krawtchouk polynomials are
\[
K_j(i; N) \;:=\; \sum_{a=0}^j (-1)^a 3^{j-a} \binom{i}{a}\binom{N-i}{j-a},
\qquad\text{so } K_0(i; N) = 1,\;\; K_1(i; N) = 3N - 4i.
\]
For any \emph{positive semidefinite} operator $M \succeq 0$ on $(\C^2)^{\otimes N}$ (not necessarily a projector), define the spin-flipped operator $\widetilde{M} := Y^{\otimes N} M^T Y^{\otimes N} \succeq 0$. Because $Y F^T Y = (-1)^{\wt(F)} F$ for every qubit Pauli $F \in \mathcal{P}_N$ (since $Y I^T Y = I$ and $Y \tau^T Y = -\tau$ for $\tau \in \{X, Y, Z\}$), the Rains shadow enumerators \cite{Rains1999} satisfy
\begin{equation}
\label{eq:shadow-psd}
S_j(M) \;:=\; \sum_{\substack{E \in \mathcal{P}_N \\ \wt(E) = j}} \Tr(M E \widetilde{M} E) \;=\; \frac{1}{2^N}\sum_{i=0}^N (-1)^i K_j(i; N)\, A_i(M) \;\ge\; 0 \qquad (0 \le j \le N),
\end{equation}
where nonnegativity follows immediately from $\Tr(M E \widetilde{M} E) = \Tr\bigl((M^{1/2} E \widetilde{M}^{1/2})(M^{1/2} E \widetilde{M}^{1/2})^\dagger\bigr) \ge 0$. Notice that \eqref{eq:shadow-psd} holds for \emph{every} $M \succeq 0$.

For a general $((n, K, 2))_2$ code projector $P$, we have $A_0(P) = K^2$, $A_1(P) = K^2 \sigma^2$, $B_0(P) = \Tr(P^2) = K$, and $B_1(P) = \sum_{\wt(E)=1} \Tr(P E P E) = \sum_{\wt(E)=1} c(E)\Tr(PE) = A_1(P)/K = K\sigma^2$. Substituting $B_0(P) = K$ and $B_1(P) = K\sigma^2$ into the quantum MacWilliams identity gives
\begin{equation}
\label{eq:macwilliams-01}
\sum_{i=0}^n A_i(P) \;=\; 2^n K,
\qquad
\sum_{i=0}^n (3n - 4i)\, A_i(P) \;=\; 2^n K \sigma^2.
\end{equation}

The key structural ingredient of our proof is the following exact single-qubit partial-trace decomposition for arbitrary (possibly impure) distance-$2$ codes.

\begin{lemma}[Shifted single-qubit partial-trace complement]
\label{lem:pt-complement}
Let $P$ be any general $((n, K, 2))_2$ quantum code projector with $n = 2m + 1$ ($m \ge 1$), single-qubit Bloch norms $r_j \in [0, 1]$, total impurity $\sigma = (\sum_{j=1}^n r_j^2)^{1/2}$, and ratio $x := K / 4^{m-1}$.
\begin{enumerate}
\item[(a)] For every site $j \in \{1, \dots, n\}$, the scaled partial trace $T_j := 2\Tr_j(P)$ acting on $(\C^2)^{\otimes(n-1)}$ decomposes as
\[
T_j \;=\; (1 + r_j) P_{j,0} + (1 - r_j) P_{j,1},
\]
where $P_{j,0}$ and $P_{j,1}$ are orthogonal projectors on $(\C^2)^{\otimes(n-1)}$ satisfying $P_{j,0} P_{j,1} = 0$. In particular, every eigenvalue of $T_j$ lies in $\{0, 1 - r_j, 1 + r_j\}$, and the \emph{shifted partial-trace complement}
\begin{equation}
\label{eq:Rj-def}
R_j \;:=\; (1 + r_j) I_{2^{n-1}} - 2\Tr_j(P) \;\succeq\; 0
\end{equation}
is positive semidefinite. When the code is pure ($r_j = 0$), $T_j$ is an orthogonal projector of rank $2K$ and $R_j = I_{2^{n-1}} - T_j$ is an orthogonal projector of rank $2^{n-1} - 2K$.
\item[(b)] The Shor--Laflamme weight enumerators of $R_j$ satisfy $A_0(R_j) = \bigl((1 + r_j)2^{n-1} - 2K\bigr)^2$ and, for every $1 \le w \le n - 1$,
\begin{equation}
\label{eq:Aw-avg}
\frac{1}{n}\sum_{j=1}^n A_w(R_j) \;=\; \frac{4(n - w)}{n}\, A_w(P).
\end{equation}
\item[(c)] Whenever $x \le 2$ (which holds unconditionally for every $((2m+1, K, 2))_2$ code with $m \ge 2$ by Rains's bound \eqref{eq:rains-thm2}),
\begin{equation}
\label{eq:A0-cs}
\frac{1}{n}\sum_{j=1}^n A_0(R_j) \;\le\; K^2\, U(x, \sigma),
\qquad
U(x, \sigma) \;:=\; \left(\frac{4}{x} - 2\right)^2 + \frac{8}{x}\left(\frac{4}{x} - 2\right)\frac{\sigma}{\sqrt{n}} + \frac{16}{n x^2}\,\sigma^2.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix $j \in \{1, \dots, n\}$. Applying a single-qubit unitary $U_j \in \SU(2)$ on qubit $j$ (which leaves $\Tr_j(P)$, $r_j$, and the distance-$2$ property invariant), we may align the Bloch vector $\mathbf{c}_j$ along the $+z$ axis so that $P Z_j P = r_j P$ and $P X_j P = P Y_j P = 0$, with $r_j \in [0, 1]$. Write $P$ in $2 \times 2$ block form with respect to the computational basis $\{\ket{0}_j, \ket{1}_j\}$ of qubit $j$:
\[
P \;=\; \begin{pmatrix} A & B \\ B^\dagger & C \end{pmatrix},
\qquad A, B, C \in \C^{2^{n-1}\times 2^{n-1}},
\]
where $A = A^\dagger \succeq 0$, $C = C^\dagger \succeq 0$, and $\Tr_j(P) = A + C$. From $P^2 = P$ and $P Z_j P = r_j P$, we have
\[
\begin{pmatrix} A^2 + B B^\dagger & A B + B C \\ B^\dagger A + C B^\dagger & B^\dagger B + C^2 \end{pmatrix} = \begin{pmatrix} A & B \\ B^\dagger & C \end{pmatrix},
\qquad
\begin{pmatrix} A^2 - B B^\dagger & A B - B C \\ B^\dagger A - C B^\dagger & B^\dagger B - C^2 \end{pmatrix} = r_j \begin{pmatrix} A & B \\ B^\dagger & C \end{pmatrix}.
\]
Adding and subtracting the $(1,1)$ and $(2,2)$ blocks yields
\[
A^2 \;=\; \frac{1 + r_j}{2}\, A, \qquad C^2 \;=\; \frac{1 - r_j}{2}\, C.
\]
Moreover, $P(X_j + i Y_j)P = 0$ has $(1,2)$-block equal to $2 A C$, so $A C = 0$ (and $C A = (A C)^\dagger = 0$). Setting $P_{j,0} := \frac{2}{1 + r_j} A$ (always well-defined since $1 + r_j \ge 1$) and $P_{j,1} := \frac{2}{1 - r_j} C$ if $r_j < 1$ (or $P_{j,1} := 0$ if $r_j = 1$, in which case $C^2 = 0$ and $C \succeq 0$ force $C = 0$), we obtain orthogonal projectors $P_{j,0}, P_{j,1}$ with $P_{j,0} P_{j,1} = 0$ and $2\Tr_j(P) = 2(A + C) = (1 + r_j)P_{j,0} + (1 - r_j)P_{j,1}$. Hence $R_j = (1 + r_j)I_{2^{n-1}} - 2\Tr_j(P) = (1 + r_j)(I - P_{j,0} - P_{j,1}) + 2r_j P_{j,1} \succeq 0$. When $r_j = 0$, $T_j = P_{j,0} + P_{j,1}$ is an orthogonal projector of rank $\Tr(T_j) = 2K$.

(b) For weight $0$, $\Tr(R_j) = (1 + r_j)2^{n-1} - 2\Tr(P) = (1 + r_j)2^{n-1} - 2K$, giving $A_0(R_j) = \Tr(R_j)^2$. For any non-identity Pauli $E' \in \mathcal{P}_{n-1}$ of weight $w \ge 1$, $\Tr(I_{2^{n-1}} E') = 0$, so
\[
\Tr(R_j E') \;=\; -2\Tr\bigl(\Tr_j(P)\, E'\bigr) \;=\; -2\Tr\bigl(P\,(I_j \otimes E')\bigr).
\]
Squaring and summing over all weight-$w$ Paulis $E' \in \mathcal{P}_{n-1}$ and all $j \in \{1, \dots, n\}$, each weight-$w$ Pauli $E \in \mathcal{P}_n$ has $I$ on exactly $n - w$ sites $j$, so $\sum_{j=1}^n A_w(R_j) = 4(n - w) A_w(P)$, proving \eqref{eq:Aw-avg}.

(c) Since $2^{n-1}/K = 4^{m}/(x \cdot 4^{m-1}) = 4/x$, we have
\[
\frac{A_0(R_j)}{K^2} \;=\; \left(\left(\frac{4}{x} - 2\right) + \frac{4}{x} r_j\right)^2 \;=\; \left(\frac{4}{x} - 2\right)^2 + \frac{8}{x}\left(\frac{4}{x} - 2\right) r_j + \frac{16}{x^2} r_j^2.
\]
Averaging over $j = 1, \dots, n$, using $\frac{1}{n}\sum_{j=1}^n r_j^2 = \sigma^2 / n$, and noting that $\frac{4}{x} - 2 \ge 0$ for $x \le 2$, the Cauchy--Schwarz inequality $\frac{1}{n}\sum_{j=1}^n r_j \le \bigl(\frac{1}{n}\sum_{j=1}^n r_j^2\bigr)^{1/2} = \sigma / \sqrt{n}$ yields \eqref{eq:A0-cs}.
\end{proof}

\section{Universal Analytic Upper Bound for All Odd \texorpdfstring{$n \ge 9$}{n >= 9}}
\label{sec:universal}

We now combine the weight-$0$ shadow inequality $S_0(P) \ge 0$ with the averaged weight-$1$ shadow inequality $S_1(R_j) \ge 0$ of Lemma~\ref{lem:pt-complement} via an explicit nonnegative quadratic certificate in the Pauli weight $i$.

\begin{theorem}[Exact cubic bound for general codes and quadratic bound for pure codes]
\label{thm:cubic}
Let $n = 2m + 1$ and let $P$ be any general $((2m+1, K, 2))_2$ quantum code with $x := K / 4^{m-1}$.
\begin{enumerate}
\item[(a)] \textbf{(General codes)} If $m \ge 3$ and $K \ge 4^{m-1}$ (i.e., $x \ge 1$), then
\begin{equation}
\label{eq:Pm}
\begin{aligned}
P_m(x) \;:=\;& (12m^3 - 8m^2)x^3 - (18m^4 + 33m^3 - 30m^2)x^2 \\
&+ (36m^4 + 12m^3 - 3m^2 - 18m + 2)x - (36m^3 - 30m^2) \;\ge\; 0.
\end{aligned}
\end{equation}
\item[(b)] \textbf{(Pure codes)} If $P$ is pure ($\sigma = 0$), then for every $m \ge 2$ and every $K \ge 1$,
\begin{equation}
\label{eq:Qm}
Q_m(x) \;:=\; 4mx^2 - (6m^2 + 15m - 2)x + 6m(2m + 1) \;\ge\; 0.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Write $A_i := A_i(P) \ge 0$. Note that $2^n / K = 8/x$, $A_0 = K^2$, and $A_1 = K^2 \sigma^2$. Also $x \le 2 - 1/m < 2$ by Rains's Theorem~2 \eqref{eq:rains-thm2} (valid for all $m \ge 2$), so Lemma~\ref{lem:pt-complement}(c) applies.

\medskip
\noindent\textbf{Step 1 (Eliminating $A_0, A_1$ and weight-$0$ shadow on $P$).}
From \eqref{eq:macwilliams-01}, subtracting the $i = 0, 1$ terms gives
\[
E_0 \;:=\; \sum_{i=2}^n A_i \;=\; K^2\!\left(\frac{8}{x} - 1 - \sigma^2\right),
\qquad
E_1 \;:=\; \sum_{i=2}^n i\,A_i \;=\; K^2\!\left(\frac{6n}{x} - \left(\frac{2}{x} + 1\right)\sigma^2\right).
\]
From $2^n S_0(P) = \sum_{i=0}^n (-1)^i A_i \ge 0$ (eq.~\eqref{eq:shadow-psd} at $j = 0$), we obtain
\[
I_0 \;:=\; \sum_{i=2}^n (-1)^i A_i \;\ge\; -K^2(1 - \sigma^2).
\]

\medskip
\noindent\textbf{Step 2 (Averaged weight-$1$ shadow on $R_j$).}
Because $R_j \succeq 0$ by Lemma~\ref{lem:pt-complement}(a), applying \eqref{eq:shadow-psd} at $N = n - 1$ and $j = 1$ (where $K_1(i; n-1) = 3(n-1) - 4i$) gives $2^{n-1} S_1(R_j) = \sum_{i=0}^{n-1} (-1)^i (3(n-1) - 4i) A_i(R_j) \ge 0$. Defining $g(i) := (3(n-1) - 4i)(n - i)$ (noting $g(n) = 0$ and $K_1(0; n-1) = 3(n-1) > 0$), averaging over $j = 1, \dots, n$, substituting \eqref{eq:Aw-avg} and \eqref{eq:A0-cs}, isolating $i = 0$ and $i = 1$, and multiplying by $n/4$ yields
\[
I_S \;:=\; \sum_{i=2}^n (-1)^i g(i)\, A_i \;\ge\; -\frac{3n(n-1)}{4}\, K^2\, U(x, \sigma) + g(1)\, K^2 \sigma^2.
\]

\medskip
\noindent\textbf{Step 3 (Exact nonnegative polynomial certificate).}
Set
\[
\alpha \;:=\; 2(6m^2 - 3m - 1),
\qquad
\beta \;:=\; -2(3m - 2),
\qquad
\gamma \;:=\; 2(2m - 1) \;>\; 0.
\]
Direct polynomial expansion using $n = 2m + 1$ and $g(i) = (6m - 4i)(2m + 1 - i) = 4i^2 - (14m + 4)i + 6m(2m + 1)$ verifies, for every integer $i \in \{2, \dots, 2m + 1\}$,
\begin{equation}
\label{eq:Phi}
\Phi(i) := \alpha + \beta i - \gamma(-1)^i - (-1)^i g(i) =
\begin{cases}
4(i - 2)(2m - i) \ge 0, & \text{even } i \in [2, 2m], \\[4pt]
4(3m - 1 - i)(2m + 1 - i) \ge 0, & \text{odd } i \in [3, 2m + 1].
\end{cases}
\end{equation}
Indeed, for even $i$ in $[2, 2m]$ both factors $(i-2)$ and $(2m-i)$ are nonnegative; for odd $i$ in $[3, 2m+1]$ we have $2m+1-i \ge 0$, and for $m \ge 2$ we also have $3m - 1 - i \ge 3m - 1 - (2m+1) = m - 2 \ge 0$.

\medskip
\noindent\textbf{Step 4 (Quadratic in $\sigma$ and completing the square).}
Because $A_i \ge 0$, $\Phi(i) \ge 0$, and $\gamma > 0$, substituting the bounds of Steps~1--2 into $0 \le K^{-2}\sum_{i=2}^n \Phi(i) A_i = K^{-2}(\alpha E_0 + \beta E_1 - \gamma I_0 - I_S)$ yields
\begin{equation}
\label{eq:quad-sigma}
0 \;\le\; c_0(m, x) + c_1(m, x)\,\sigma + c_2(m, x)\,\sigma^2,
\end{equation}
where collecting powers of $\sigma$ gives the exact rational expressions
\begin{align*}
c_0(m, x) &\;=\; \frac{4}{x^2}\, Q_m(x), \\
c_1(m, x) &\;=\; \frac{24m\sqrt{2m + 1}\,(2 - x)}{x^2}, \\
c_2(m, x) &\;=\; -\frac{4}{x^2}\, D(m, x), \qquad D(m, x) \;:=\; (6m^2 - 4m)x^2 - (3m - 2)x - 6m.
\end{align*}
If $P$ is pure ($\sigma = 0$), \eqref{eq:quad-sigma} immediately becomes $c_0(m, x) \ge 0$, which is equivalent to $Q_m(x) \ge 0$, proving~(b) for all $m \ge 2$ and $K \ge 1$.

For general codes with $m \ge 3$ and $x \ge 1$, substitute $m = 3 + u$ and $x = 1 + v$ ($u, v \ge 0$):
\[
D(3 + u, 1 + v) \;=\; (6u^2 + 32u + 42)v^2 + (12u^2 + 61u + 77)v + (6u^2 + 23u + 17) \;>\; 0.
\]
Hence $c_2(m, x) < 0$ strictly for all $m \ge 3$ and $x \ge 1$. Maximizing the strictly concave quadratic \eqref{eq:quad-sigma} over all $\sigma \in \R$ gives
\[
0 \;\le\; c_0(m, x) - \frac{c_1(m, x)^2}{4 c_2(m, x)} \;=\; \frac{8\, P_m(x)}{x\, D(m, x)}.
\]
Since $x > 0$ and $D(m, x) > 0$, this is equivalent to $P_m(x) \ge 0$, proving~(a).
\end{proof}

\begin{remark}[Necessity of $K \ge 4^{m-1}$, tightness at $n = 5$, and $n = 7$]
\label{rem:x-ge-1}
The hypothesis $K \ge 4^{m-1}$ ($x \ge 1$) in Theorem~\ref{thm:cubic}(a) is genuinely required: $P_m(0) = -(36m^3 - 30m^2) < 0$, and at small $x$ the quadratic \eqref{eq:quad-sigma} becomes convex ($D(m, x) < 0$), so maximizing over $\sigma$ is invalid. Concretely, taking the explicit multi-qubit asymmetric impure $((7, 4, 2))_2$ code formed by tensoring a skewed two-qubit state $\cos(0.4)\ket{00}+\sin(0.4)\ket{11}$ with a skewed five-qubit code $\cos(0.25)\ket{0}\otimes[[4,2,2]]_2 + \sin(0.25)\ket{1}\otimes(X_1[[4,2,2]]_2)$ gives $m = 3$, $x = 1/4$, $\sigma \approx 1.319$, $D(3, 1/4) = -137/8 < 0$, and $P_3(1/4) = -151/4 = -37.75 < 0$ (while \eqref{eq:quad-sigma} itself remains strictly positive at $+15505.8$).

At $m = 2$ ($n = 5$), the pure quadratic \eqref{eq:Qm} evaluates to $Q_2(3/2) = 0$, so Theorem~\ref{thm:cubic}(b) is \emph{exact} on the optimal $((5, 6, 2))_2$ code ($x = 6/4 = 3/2$). At $m = 3$ ($n = 7$), Theorem~\ref{thm:cubic} already strictly improves Rains's real bound $80/3 \approx 26.6667$: $P_3(5/3) = -42 < 0$ and $Q_3(5/3) = -7/3 < 0$, yielding $16\,x_{\mathrm{gen}}(3) \approx 26.2589$ and $16\,x_{\mathrm{pure}}(3) \approx 26.0172$, although both integer floors remain $26$ (ruling out $K = 26$ at $n = 7$ required three-copy coupling \cite{Xiang2026A49}). For every $m \ge 4$, Theorem~\ref{thm:cubic} strictly improves Rains's integer bound as well.
\end{remark}

\begin{theorem}[Unconditional closed-form bound and asymptotics for all odd $n \ge 9$]
\label{thm:all-m}
For every integer $m \ge 4$ (i.e., every odd block length $n = 2m + 1 \ge 9$) and every general $((2m+1, K, 2))_2$ quantum code (with arbitrary $K \ge 1$),
\begin{equation}
\label{eq:closed-form}
K_{\max}^{(2)}(2m + 1, 2) \;<\; 4^{m-1}\!\left(2 - \frac{4}{3m} + \frac{1}{m^2}\right) \;<\; 4^{m-1}\!\left(2 - \frac{1}{m}\right).
\end{equation}
Moreover, $P_m(2 - 1/m) < 0$ for all $m \ge 3$, and as $m \to \infty$ the unique roots $x_{\mathrm{gen}}(m), x_{\mathrm{pure}}(m) \in (1, 2)$ of $P_m(x) = 0$ and $Q_m(x) = 0$ satisfy
\begin{align}
x_{\mathrm{gen}}(m) &\;=\; 2 - \frac{4}{3m} + \frac{4}{9m^2} + \frac{28}{27m^3} + \frac{4}{81m^4} + O(m^{-5}), \label{eq:asym-gen} \\
x_{\mathrm{pure}}(m) &\;=\; 2 - \frac{4}{3m} + \frac{4}{9m^2} + \frac{22}{27m^3} - \frac{41}{81m^4} + O(m^{-5}). \label{eq:asym-pure}
\end{align}
\end{theorem}

\begin{proof}
Let $m \ge 4$ and set $x_{\mathrm{lo}}(m) := 2 - \frac{4}{3m} + \frac{1}{m^2}$. Since $x_{\mathrm{lo}}(m) \ge 2 - \frac{1}{3} + \frac{1}{16} > 1$, any code with $K < 4^{m-1}$ satisfies \eqref{eq:closed-form} trivially, so we may assume $K \ge 4^{m-1}$ ($x \ge 1$) and invoke Theorem~\ref{thm:cubic}(a): $P_m(x) \ge 0$, together with $x \le 2$ by \eqref{eq:rains-thm2}.

Setting $m = 4 + u$ ($u \ge 0$), direct algebraic expansion in $\Z[u]$ yields three polynomials with strictly positive integer coefficients:
\begin{align*}
-27m^4 P_m(x_{\mathrm{lo}}(m)) &\;=\; 540 u^6 + 10872 u^5 + 91443 u^4 + 410737 u^3 \\
&\qquad + 1037676 u^2 + 1395852 u + 779656 \;>\; 0, \\
-3m^2 P_m'(x_{\mathrm{lo}}(m)) &\;=\; 108 u^6 + 2376 u^5 + 21957 u^4 + 108876 u^3 \\
&\qquad + 305078 u^2 + 457540 u + 286712 \;>\; 0, \\
-P_m''(2) &\;=\; 36 u^4 + 498 u^3 + 2556 u^2 + 5760 u + 4800 \;>\; 0.
\end{align*}
Because $P_m'''(x) = 6(12m^3 - 8m^2) > 0$, the second derivative $P_m''$ is strictly increasing, so $P_m''(x) \le P_m''(2) < 0$ for every $x \le 2$. Consequently, $P_m'$ is strictly decreasing on $(-\infty, 2]$, so $P_m'(x) \le P_m'(x_{\mathrm{lo}}(m)) < 0$ for every $x \in [x_{\mathrm{lo}}(m), 2]$. Therefore $P_m$ is strictly decreasing on $[x_{\mathrm{lo}}(m), 2]$, implying $P_m(x) \le P_m(x_{\mathrm{lo}}(m)) < 0$ on the entire interval $[x_{\mathrm{lo}}(m), 2]$. Since $P_m(x) \ge 0$ and $x \le 2$, we conclude $x < x_{\mathrm{lo}}(m)$, proving the first inequality of \eqref{eq:closed-form}; the second holds for all $m \ge 4$ because $\frac{4}{3m} - \frac{1}{m^2} - \frac{1}{m} = \frac{m - 3}{3m^2} > 0$.

At Rains's bound $x = 2 - 1/m$, substituting $m = 3 + u$ ($u \ge 0$) gives
\[
-m\, P_m\!\left(2 - \frac{1}{m}\right) \;=\; 2(2m + 1)(3m^3 - 11m^2 + 10m - 3) \;=\; 2(2m + 1)(3u^3 + 16u^2 + 25u + 9) \;>\; 0
\]
for every $m \ge 3$. Moreover, for all $m \ge 3$, $P_m(1) = 18m^4 - 45m^3 + 49m^2 - 18m + 2 = 9m^3(2m - 5) + 49m^2 - 18m + 2 > 0$, $P_m(2) = -4(12m^3 - 20m^2 + 9m - 1) < 0$, and $P_m''(x) \le P_m''(2) = -36m^4 + 78m^3 - 36m^2 < 0$ on $(-\infty, 2]$; strict concavity on $[1, 2]$ therefore guarantees a unique root $x_{\mathrm{gen}}(m) \in (1, 2)$ and implies that a single check $P_m((K_{\mathrm{gen}}+1)/4^{m-1}) < 0$ excludes every integer $K \in [K_{\mathrm{gen}}+1, 2\cdot 4^{m-1}]$ in Table~\ref{tab:records} (likewise $Q_m(1) = 6m^2 - 5m + 2 > 0$ and $Q_m(2) = 4 - 8m < 0$ give a unique root $x_{\mathrm{pure}}(m) \in (1, 2)$ for the quadratic $Q_m$). Finally, substituting $x = 2 + a_1 m^{-1} + a_2 m^{-2} + a_3 m^{-3} + a_4 m^{-4} + O(m^{-5})$ into $m^{-4} P_m(x) = 0$ and $m^{-2} Q_m(x) = 0$ and equating powers of $m^{-1}$ yields \eqref{eq:asym-gen}--\eqref{eq:asym-pure}.
\end{proof}

\section{Uniqueness to Binary Codes (\texorpdfstring{$q = 2$}{q = 2})}
\label{sec:qudit}

It is natural to ask whether the mechanism of Lemma~\ref{lem:pt-complement} and Theorem~\ref{thm:cubic} extends to nonbinary odd-length distance-$2$ codes $((2m+1, K, 2))_q$ of local dimension $q \ge 3$, where the quantum Singleton bound is $K \le q^{n-2}$. We prove that it is \emph{uniquely binary}: no analogous two-copy plus single-qudit partial-trace complement obstruction exists for any $q \ge 3$.

For any $q \ge 2$ and any PSD operator $M \succeq 0$ on $(\C^q)^{\otimes N}$, let $A_i(M)$ denote the weight-$i$ Shor--Laflamme enumerator with respect to a unitary error basis on $\C^q$ (such as the Weyl--Heisenberg basis). The $q$-ary Krawtchouk polynomials and universal qudit Rains shadow coefficients \cite{HuberEltschka2018,HuberGrassl2020} are given by
\begin{align*}
K_j(i; N, q^2) &\;=\; \sum_{a=0}^j (-1)^a (q^2 - 1)^{j-a}\binom{i}{a}\binom{N-i}{j-a}, \\
c_j(i; N, q) &\;=\; \sum_{a} \binom{i}{a}\binom{N-i}{j-a} (-1)^{i-a} (q + 1)^{j-a} (q - 1)^{N - i - j + a},
\end{align*}
so that $q^N B_j(M) = \sum_{i=0}^N K_j(i; N, q^2) A_i(M) \ge 0$ and $q^N S_j(M) = \sum_{i=0}^N c_j(i; N, q) A_i(M) \ge 0$. For a pure $((n, K, 2))_q$ code $P$, $T_j := q\Tr_j(P)$ remains an orthogonal projector of rank $qK$ on $(\C^q)^{\otimes(n-1)}$, so $R_j := I_{q^{n-1}} - q\Tr_j(P)$ is an orthogonal projector of rank $K' = q^{n-1} - qK$ with $A_0(R_j) = (K')^2$ and $\frac{1}{n}\sum_{j=1}^n A_w(R_j) = \frac{q^2(n-w)}{n} A_w(P)$ for $1 \le w \le n - 1$.

\begin{proposition}[Strict binary uniqueness of the odd-$n$, $\delta = 2$ obstruction]
\label{prop:qudit}
Let $n = 2m + 1 \ge 3$ be odd and $q \ge 2$ an integer.
\begin{enumerate}
\item[(a)] For every odd $q$ and every $q$ divisible by $4$, exact quantum MDS stabilizer codes $[[2m+1, 2m-1, 2]]_q$ attaining the Singleton bound $K = q^{n-2}$ exist \cite[Theorem~12]{GrasslRotteler2015}.
\item[(b)] Consider the two-point candidate enumerator at the Singleton ceiling $K = q^{n-2}$:
\[
a_0 \;=\; 1, \qquad a_n \;=\; q^2 - 1, \qquad a_1 = a_2 = \dots = a_{n-1} \;=\; 0,
\]
with $A_i(P) = K^2 a_i$. For \emph{every} integer $q \ge 3$ and \emph{every} odd $n \ge 3$ (including all $q \equiv 2 \pmod 4$ with $q \ge 6$), this candidate satisfies every constraint of the full pure two-copy Rains and single-qudit partial-trace complement LP: normalization $\sum_i a_i = q^n / K$, purity $B_1(P) = 0$, $B_j(P) \ge 0$, $K B_j(P) \ge A_j(P)$ ($2 \le j \le n$), $S_j(P) \ge 0$ ($0 \le j \le n$), and identically vanishing complement enumerators $A_w(R_j) = B_w(R_j) = S_w(R_j) = 0$ (since $K' = q^{n-1} - qK = 0$). By contrast, at $q = 2$ the same candidate violates $S_0(P) \ge 0$ with $2^n S_0(P)/K^2 = -2 < 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(a) is \cite[Theorem~12]{GrasslRotteler2015}. For~(b), $\sum_{i=0}^n a_i = 1 + (q^2 - 1) = q^2 = q^n / K$, and $K_1(0; n, q^2) a_0 + K_1(n; n, q^2) a_n = n(q^2 - 1) - n(q^2 - 1) = 0$, so $B_1(P) = 0$. Because $K = q^{n-2}$, we have $K' = q^{n-1} - qK = 0$, and $a_1 = \dots = a_{n-1} = 0$, so $A_w(R_j) = 0$ for all $0 \le w \le n - 1$, making all complement constraints hold as $0 = 0$.

For $2 \le j \le n$, $q^n B_j(P)/K^2 = \binom{n}{j}\bigl((q^2 - 1)^j + (-1)^j(q^2 - 1)\bigr)$. When $2 \le j \le n - 1$, $a_j = 0$ and $(q^2-1)^j \ge (q^2-1)^2 > q^2 - 1$, so $K B_j(P) > 0 = A_j(P)$. When $j = n$ (odd), $K B_n(P)/K^2 = q^{-2}\bigl((q^2 - 1)^n - (q^2 - 1)\bigr) \ge (q^2 - 1)\cdot \frac{(q^2 - 1)^2 - 1}{q^2} = (q^2 - 1)(q^2 - 2) \ge q^2 - 1 = a_n$ for all $q \ge 2$ and $n \ge 3$.

Finally, for $0 \le j \le n$, evaluating $c_j(0; n, q) = \binom{n}{j}(q+1)^j(q-1)^{n-j}$ and $c_j(n; n, q) = \binom{n}{j}(-1)^{n-j}$ (the unique term $a = j$) yields
\[
\frac{q^n S_j(P)}{K^2} \;=\; \binom{n}{j}\Bigl((q + 1)^j (q - 1)^{n - j} + (-1)^{n - j}(q^2 - 1)\Bigr).
\]
At $q = 2$ and $j = 0$ (odd $n$), $(q-1)^n = 1$ gives $2^n S_0(P)/K^2 = 1 - 3 = -2 < 0$. For every $q \ge 3$ and every odd $n \ge 3$: at $j = 0$, $(q-1)^n - (q^2 - 1) = (q-1)\bigl((q-1)^{n-1} - (q+1)\bigr) \ge (q-1)(q^2 - 3q) \ge 0$; at $1 \le j \le n - 1$, $(q+1)^j(q-1)^{n-j} \ge (q+1)(q-1) = q^2 - 1$; and at $j = n$, $(-1)^0 = +1 > 0$. Thus $S_j(P) \ge 0$ holds for every $0 \le j \le n$.
\end{proof}

Structurally, the factor $(q - 1)^{N - i - j + a}$ in $c_j(i; N, q)$ collapses identically to $1$---producing pure alternating $(-1)^i K_j(i; N)$ shadow cancellation---if and only if $q = 2$, reflecting the unique Lie-algebra isomorphism $\mathfrak{su}(2) \cong \mathfrak{sp}(2)$ that renders $Y(\cdot)^T Y = -(\cdot)$ on all traceless single-qubit operators.

\section{Pure Three-Copy Coupled Partial-Trace SDP and Exact Rational \texorpdfstring{$LDL^T$}{LDLT} Certificates}
\label{sec:3copy}

For pure odd-length distance-$2$ codes, we can tighten the analytic quadratic bound $Q_m(x) \ge 0$ further by coupling the three-copy Terwilliger-algebra SDP of Angl\`es Munn\'e, Nemec, and Huber \cite{MNH2025,MH2026} on $n$ qubits with the single-qubit partial-trace projector $T_j = 2\Tr_j(P)$ and its complement $I_{2^{n-1}} - T_j$ on $n - 1$ qubits.

\subsection{Single-Qubit Three-Copy Commutant and Exact \texorpdfstring{$\Q[i]$}{Q[i]} Algebra}

On a single qubit $(\C^2)^{\otimes 3}$, the commutant algebra $\End_{\SU(2)}((\C^2)^{\otimes 3})$ is spanned by five pairwise Hilbert--Schmidt orthogonal Hermitian operators:
\[
E_0 = I^{\otimes 3}, \quad
E_1 = \sum_{\tau} \tau \otimes \tau \otimes I, \quad
E_2 = \sum_{\tau} \tau \otimes I \otimes \tau, \quad
E_3 = \sum_{\tau} I \otimes \tau \otimes \tau, \quad
E_4 = \sum_{a,b,c} \varepsilon_{abc}\,\tau_a \otimes \tau_b \otimes \tau_c,
\]
where $\tau \in \{X, Y, Z\}$, $(\tau_1, \tau_2, \tau_3) = (X, Y, Z)$, and $\varepsilon_{abc}$ is the Levi-Civita symbol, with squared norms $\|E_0\|_F^2 = 8$, $\|E_1\|_F^2 = \|E_2\|_F^2 = \|E_3\|_F^2 = 24$, and $\|E_4\|_F^2 = 48$. Let $\SWAP_{12} = \frac{1}{2}(E_0 + E_1)$, $\SWAP_{23} = \frac{1}{2}(E_0 + E_3)$, and $\CYC_{123} = \SWAP_{12}\SWAP_{23}$. Right multiplication in the basis $(E_0, E_1, E_2, E_3, E_4)$ satisfies $E_a \SWAP_{12} = \sum_{b=0}^4 (R_{\SWAP_{12}})_{a,b} E_b$ and $E_a \CYC_{123} = \sum_{b=0}^4 (R_{\CYC_{123}})_{a,b} E_b$, with exact matrices over $\Q[i]$:
\[
\begingroup
\renewcommand{\arraystretch}{1.25}
R_{\SWAP_{12}} = \begin{pmatrix}
\tfrac{1}{2} & \tfrac{1}{2} & 0 & 0 & 0 \\
\tfrac{3}{2} & -\tfrac{1}{2} & 0 & 0 & 0 \\
0 & 0 & \tfrac{1}{2} & \tfrac{1}{2} & -\tfrac{i}{2} \\
0 & 0 & \tfrac{1}{2} & \tfrac{1}{2} & \tfrac{i}{2} \\
0 & 0 & i & -i & 0
\end{pmatrix},
\qquad
R_{\CYC_{123}} = \begin{pmatrix}
\tfrac{1}{4} & \tfrac{1}{4} & \tfrac{1}{4} & \tfrac{1}{4} & -\tfrac{i}{4} \\
\tfrac{3}{4} & -\tfrac{1}{4} & -\tfrac{1}{4} & \tfrac{3}{4} & \tfrac{i}{4} \\
\tfrac{3}{4} & \tfrac{3}{4} & -\tfrac{1}{4} & -\tfrac{1}{4} & \tfrac{i}{4} \\
\tfrac{3}{4} & -\tfrac{1}{4} & \tfrac{3}{4} & -\tfrac{1}{4} & \tfrac{i}{4} \\
-\tfrac{3i}{2} & \tfrac{i}{2} & \tfrac{i}{2} & \tfrac{i}{2} & -\tfrac{1}{2}
\end{pmatrix}.
\endgroup
\]
Both $5 \times 5$ matrices are independently verified from scratch via exact $8 \times 8$ $\Q[i]$ matrix multiplication in \texttt{verify\_all.py}.

\subsection{Coupled Partial-Trace Moment Model and Dual Soundness}

For a pure $((n, K, 2))_2$ code projector $P$, symmetrizing $P^{\otimes 3}$ over $\SU(2)^{\otimes n} \rtimes S_n$ and copy permutations $S_3$ reduces the three-copy moments to real variables $y_\tau := \Tr\bigl(P^{\otimes 3} \mathcal{E}_\tau\bigr)$ indexed by canonical $5$-tuples $\tau = (n_0, n_1, n_2, n_3, n_4)$ with $\sum_{a=0}^4 n_a = n$, $n_4$ even, and $n_1 \le n_2 \le n_3$, where $\mathcal{E}_\tau$ is the average of tensor products containing $n_a$ factors of $E_a$ ($109$ variables at $n = 9$ and $192$ variables at $n = 11$).

The moment vector $y \in \R^{m_{\mathrm{vars}}}$ of any pure $((n, K, 2))_2$ code satisfies three classes of exact linear and semidefinite constraints:
\begin{enumerate}
\item \textbf{Exact linear equalities $A_{\mathrm{eq}} y = b_{\mathrm{eq}}$:} Normalization $y_{(n,0,0,0,0)} = K^3$; projector idempotency identities $\Tr\bigl((P^{\otimes 3} \SWAP_{12}^{\otimes n}) \mathcal{O}\bigr) = \frac{1}{K}\Tr(P^{\otimes 3} \mathcal{O})$ obtained from $P^2 = P$ by expanding $R_{\SWAP_{12}}$ across $n-w$ sites of $E_0$ and $w$ sites of $E_3$; single-site and two-site Knill--Laflamme identities built via $R_{\SWAP_{12}}$ and $R_{\CYC_{123}}$; purity constraints $y_\tau = 0$ whenever any copy weight $n_1 + n_2 + n_4$, $n_1 + n_3 + n_4$, or $n_2 + n_3 + n_4$ equals $1$; and $(n-1)$-qubit trace and idempotency equalities of the pure partial-trace projector $T_j = 2\Tr_j(P)$ (which has rank $2K$ by Lemma~\ref{lem:pt-complement}(a)). Critically, for every $(n-1)$-qubit Pauli triple $E' = E'_1 \otimes E'_2 \otimes E'_3$,
\begin{equation}
\label{eq:pt-coupling}
\Tr\bigl(T_j^{\otimes 3} E'\bigr) \;=\; 8\,\Tr\bigl(P^{\otimes 3}(E_{0,j} \otimes E')\bigr),
\end{equation}
so the averaged $(n-1)$-qubit three-copy moments of $T_j$ are exactly $8\, y_{(m_0+1, m_1, m_2, m_3, m_4)}$.

\item \textbf{Homogeneous two-copy inequalities $G y \ge 0$:} Using $A_w(P) = \frac{1}{K}\binom{n}{w} y_{(n-w,0,0,w,0)}$ and $A_w(Q') = \frac{4(n-w)}{n} A_w(P)$ ($1 \le w \le n - 1$, $Q'_j = I_{2^{n-1}} - T_j$ of rank $K' = 2^{n-1} - 2K$), we include $A_j(P) \ge 0$, $S_j(P) \ge 0$, $K B_j(P) - A_j(P) \ge 0$ ($j \ge 2$), and $B_j(Q') \ge 0$, $S_j(Q') \ge 0$, $K' B_j(Q') - A_j(Q') \ge 0$ ($0 \le j \le n - 1$).

\item \textbf{Terwilliger PSD blocks $F_r(y) \succeq 0$:} Following \cite{MNH2025,MH2026}, for any Hermitian $M$ and PSD $M_3 \succeq 0$ on $(\C^2)^{\otimes N}$, the matrix $\Gamma_{E,F}(M, M, M_3) := \Tr(M E)\Tr(M F)\Tr(M_3 EF)$ indexed by $E, F \in \mathcal{P}_N$ is positive semidefinite, since $v^\dagger \Gamma(M, M, M_3) v = \Tr(M_3 X^\dagger X) \ge 0$ with $X := \sum_{F \in \mathcal{P}_N} v_F \Tr(M F) F$. It block-diagonalizes under the Terwilliger algebra of the binary Hamming scheme into symmetric blocks indexed by $(a, k)$ ($0 \le a \le k \le \lfloor(N+a)/2\rfloor$) of size $N + a - 2k + 1$. We include the four coupled block families: $\Gamma(P, P, P)$ and $\Gamma(P, P, \widetilde{P})$ on $n$ qubits, together with $\Gamma(T_j, T_j, I - T_j)$ and $\Gamma(T_j, T_j, I - \widetilde{T}_j)$ on $n - 1$ qubits mapped into $y$ via \eqref{eq:pt-coupling}.
\end{enumerate}

\begin{proposition}[Dual infeasibility soundness]
\label{prop:dual-sound}
Suppose there exist rational dual multipliers $\nu \in \Q^{n_{\mathrm{eq}}}$, $\lambda \in \Q_{\ge 0}^{n_{\mathrm{in}}}$, and symmetric rational matrices $Z_r \in \Q^{s_r \times s_r}$ ($1 \le r \le n_{\mathrm{blk}}$) such that:
\begin{enumerate}
\item[(i)] $\nu^T b_{\mathrm{eq}} > 0$ strictly;
\item[(ii)] every $Z_r$ admits an exact rational $LDL^T$ factorization with all diagonal pivots strictly positive ($Z_r \succ 0$);
\item[(iii)] exact stationarity holds on every variable $c \in \{1, \dots, m_{\mathrm{vars}}\}$:
\[
(A_{\mathrm{eq}}^T \nu)_c + (G^T \lambda)_c + \sum_{r=1}^{n_{\mathrm{blk}}} \Tr\!\bigl(Z_r F_{r,c}\bigr) \;=\; 0.
\]
\end{enumerate}
Then no pure $((n, K, 2))_2$ quantum code exists.
\end{proposition}

\begin{proof}
If a pure $((n, K, 2))_2$ code existed, its moment vector $y$ would satisfy $A_{\mathrm{eq}} y = b_{\mathrm{eq}}$, $G y \ge 0$, and $F_r(y) = \sum_c y_c F_{r,c} \succeq 0$. Taking the inner product of~(iii) with $y$ yields the contradiction
\[
0 \;=\; \nu^T(A_{\mathrm{eq}} y) + \lambda^T(G y) + \sum_{r=1}^{n_{\mathrm{blk}}} \Tr\!\bigl(Z_r F_r(y)\bigr) \;\ge\; \nu^T b_{\mathrm{eq}} \;>\; 0. \qedhere
\]
\end{proof}

Applying exact rational basis projection and pure-\texttt{Fraction} $LDL^T$ verification to the max-margin dual SDP yields four certificates establishing our sharpest pure-code bounds at $n = 9$ and $n = 11$.

\begin{theorem}[Exact three-copy pure-code bounds at $n = 9$ and $n = 11$]
\label{thm:3copy}
No pure $((9, 109, 2))_2$ code exists, and no pure $((11, K, 2))_2$ code exists for $K \in \{447, 448, 449\}$. Combined with Theorem~\ref{thm:cubic}(b) ($Q_4(110/64) < 0 \implies K_{\mathrm{pure}} \le 109$ and $Q_5(450/256) < 0 \implies K_{\mathrm{pure}} \le 449$),
\[
K_{\max,\mathrm{pure}}^{(2)}(9, 2) \;\le\; 108
\qquad\text{and}\qquad
K_{\max,\mathrm{pure}}^{(2)}(11, 2) \;\le\; 446.
\]
\end{theorem}

\begin{proof}
The four exact rational dual certificates summarized in Table~\ref{tab:certs} satisfy hypotheses~(i)--(iii) of Proposition~\ref{prop:dual-sound} with zero floating-point operations (replayed in \texttt{verify\_all.py}).
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{Summary of the four exact rational $LDL^T$ dual infeasibility certificates verifying Theorem~\ref{thm:3copy}. All $(n, K, \delta, \mathrm{pure})$ target bindings, stationarity equations, and $LDL^T$ pivot checks are enforced unconditionally in exact $\Q$ arithmetic using only Python~3 \texttt{fractions.Fraction} (with zero \texttt{assert}-only checks). Displayed entries in the ``Min Pivot'' and ``Approx.\ $\nu^T b_{\mathrm{eq}}$'' columns are rounded scientific-notation summaries of the exact rational numbers archived in \texttt{certs/}.}
\label{tab:certs}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Target Code & Vars & Eqs/Ineqs & Blks & $LDL^T$ Pivots & Min Pivot & Approx.\ $\nu^T b_{\mathrm{eq}}$ & Size \\
\midrule
Pure $((9, 109, 2))_2$  & 109 & 34 / 55 & 110 & $440/440$ & $3.46 \times 10^{-6}$ & $+1.000000 \times 10^{-3}$ & 81.2\,KB \\
Pure $((11, 449, 2))_2$ & 192 & 42 / 67 & 156 & $728/728$ & $1.92 \times 10^{-10}$ & $+9.999996 \times 10^{-4}$ & 168.1\,KB \\
Pure $((11, 448, 2))_2$ & 192 & 42 / 67 & 156 & $728/728$ & $3.02 \times 10^{-10}$ & $+9.999988 \times 10^{-4}$ & 178.9\,KB \\
Pure $((11, 447, 2))_2$ & 192 & 42 / 67 & 156 & $728/728$ & $2.26 \times 10^{-10}$ & $+1.000005 \times 10^{-3}$ & 205.0\,KB \\
\bottomrule
\end{tabular}
\end{table}

\section{Comparison with Literature Tables and Open Problems}
\label{sec:comparison}

Table~\ref{tab:records} compares our certified general and pure upper bounds for all odd $9 \le n \le 25$ against both the online Huber--Grassl nonadditive SDP table \cite{MH2026,HuberBounds} (which lists Rains's Theorem~2 bound $\lfloor 4^{m-1}(2 - 1/m) \rfloor$) and the sharpest prior published literature bounds incorporating Rains's Theorem~3 \cite{Rains1999} ($111$ at $n = 9$ and $30719$ at $n = 17$).

\begin{table}[ht]
\centering
\footnotesize
\caption{Certified upper bounds on $K_{\max}^{(2)}(2m+1, 2)$ for odd $9 \le n \le 25$. Known lower bounds for $9 \le n \le 19$ are from \cite{ROJ2019,SSW2007,HuberBounds}. ``Rains Thm~2'' gives $\lfloor 4^{m-1}(2 - 1/m) \rfloor$ as printed in \cite{MH2026,HuberBounds}; ``Prior Lit.'' additionally accounts for Rains's Theorem~3 \cite{Rains1999} at $n = 9, 17$. General upper bounds follow from $P_m((K_{\mathrm{gen}}+1)/4^{m-1}) < 0$ (Theorem~\ref{thm:cubic}(a)), pure 2-copy bounds from $Q_m((K_{\mathrm{pure}}+1)/4^{m-1}) < 0$ (Theorem~\ref{thm:cubic}(b)), and pure 3-copy bounds from Theorem~\ref{thm:3copy}.}
\label{tab:records}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}ccccccccc@{}}
\toprule
$n$ & $m$ & Lower & Rains Thm~2 & Prior Lit. & \textbf{New General} & Drop vs.\ & \textbf{New Pure} & \textbf{New Pure} \\
 & & \cite{ROJ2019,HuberBounds} & (\texttt{sdp.md}) & (incl.\ Thm~3) & ($P_m \ge 0$) & \texttt{sdp.md} / Lit. & (2-copy $Q_m$) & (3-copy $LDL^T$) \\
\midrule
9  & 4  & 100    & 112     & 111     & \textbf{109}     & $-3$ / $-2$       & 109             & \textbf{108} \\
11 & 5  & 416    & 460     & 460     & \textbf{450}     & $-10$             & 449             & \textbf{446} \\
13 & 6  & 1586   & 1877    & 1877    & \textbf{1837}    & $-40$             & \textbf{1836}   & --- \\
15 & 7  & 6476   & 7606    & 7606    & \textbf{7461}    & $-145$            & \textbf{7457}   & --- \\
17 & 8  & 26333  & 30720   & 30719   & \textbf{30184}   & $-536$ / $-535$   & \textbf{30174}  & --- \\
19 & 9  & 106762 & 123790  & 123790  & \textbf{121815}  & $-1{,}975$        & \textbf{121789} & --- \\
21 & 10 & ---    & 498073  & 498073  & \textbf{490771}  & $-7{,}302$        & \textbf{490698} & --- \\
23 & 11 & ---    & 2001826 & 2001826 & \textbf{1974718} & $-27{,}108$       & \textbf{1974502}& --- \\
25 & 12 & ---    & 8039082 & 8039082 & \textbf{7938031} & $-101{,}051$      & \textbf{7937377}& --- \\
\bottomrule
\end{tabular}
\end{table}

Two technical observations merit explicit mention:
\begin{itemize}
\item \textbf{Tightness of $P_m$ and $Q_m$ within two-copy LPs:} Solving the full two-copy Rains plus single-qubit partial-trace complement LP (imposing all $A_j \ge 0$, $S_j(P) \ge 0$, $K B_j(P) \ge A_j(P)$, $B_j(R) \ge 0$, $S_j(R) \ge 0$, and $\frac{1}{n}\sum_j r_j \in [0, \sigma/\sqrt{n}]$) confirms that $Q_m(x) \ge 0$ achieves the \emph{exact} pure two-copy LP optimum at every $n \in \{7, 9, \dots, 19\}$ (verified in exact quadratic fields $\Q(\sqrt{\Delta})$ in \texttt{verify\_all.py}). For general codes at $n = 19$, the integer $K = 121815$ remains feasible in the full two-copy plus partial-trace LP relaxation: an explicit exact rational primal witness with uniform per-site Bloch norm $r_j = 583/250000$ ($\sigma = \sqrt{19}\,r \approx 0.010165$) and five-point support $a_i = A_i(P)/K^2$ on $i \in \{0, 1, 2, 18, 19\}$ is archived with all $98$ row-by-row exact rational slacks in \texttt{certs/\allowbreak general\_\allowbreak lp\_\allowbreak witness\_\allowbreak 19\_\allowbreak 121815\_\allowbreak 2.json} and checked in exact $\Q$ arithmetic by \texttt{verify\_all.py} ($S_0(P) = 0$ exactly and minimum complement shadow slack $2^{18} S_1(R)/K^2 \approx 5.85 \times 10^{-9} > 0$). This primal point is a witness of the LP relaxation (not a quantum code), confirming that $121815$ is the exact integer ceiling of the general two-copy plus single-qubit complement relaxation.
\item \textbf{Remaining asymptotic gap and open questions:} While Theorem~\ref{thm:all-m} increases the asymptotic deficit below $2^{2m-1}$ by $+33.3\%$ (from $1/m$ to $\frac{4}{3m}$), a substantial asymptotic gap remains between the Smolin--Smith--Wehner lower bound $2^{2m-1}(1 - \Theta(m^{-1/2}))$ and our $2^{2m-1}(1 - \Theta(m^{-1}))$ upper bound. Three concrete open problems stand out: (i) deciding whether split-qubit box SDPs (as in \cite{Xiang2026A49}) can push \emph{general} $((9, K, 2))_2$ down to $108$ (note that at $m = 4, K = 109$, eq.~\eqref{eq:quad-sigma} already restricts $\sigma \in [0, 0.1177]$); (ii) extending pure three-copy $LDL^T$ certificates to $n \ge 13$ and investigating multi-qubit partial-trace complements to improve the constant $\frac{4}{3}$; and (iii) determining the true asymptotic scaling of $1 - K_{\max}^{(2)}(2m+1, 2)/2^{2m-1}$ as $m \to \infty$.
\end{itemize}

\section{Reproducibility and Exact Zero-Float Verification}
\label{sec:repro}

All proofs, exact rational polynomials, qudit obstruction checks, $8\times 8$ $\Q[i]$ Pauli tensor checks, and $LDL^T$ certificates are publicly archived at
\begin{center}
\url{https://github.com/xccElephant/odd-n-binary-quantum-codes}
\end{center}
Verification requires only Python~3.10+ with the standard library (\texttt{fractions.Fraction}, \texttt{json}, \texttt{math}, \texttt{pathlib}) and uses zero third-party packages, zero floating-point operations in any verification check, and zero \texttt{assert}-only checks (all checks raise unconditional exceptions under both \texttt{python3 -I} and \texttt{python3 -O}):
\begin{verbatim}
sha256sum -c SHA256SUMS.txt
python3 -I verify_all.py
python3 -O verify_all.py
python3 -I tests/test_regression.py
\end{verbatim}
On a single CPU core, \texttt{verify\_all.py} completes in approximately $4$ seconds and independently replays:
\begin{enumerate}
\item exact symbolic polynomial identities in $\Q[m, i]$, $\Q[m, x]$, $\Q[u, v]$, and $\Q[u]$ for $\Phi_{\mathrm{even}}(i)$, $\Phi_{\mathrm{odd}}(i)$, $c_0, c_1, c_2$, the completing-the-square identity $Q_m D + 9m^2(2m+1)(2-x)^2 = 2x P_m$, all shifted-Taylor positivity certificates ($D > 0$ for all $m \ge 3, x \ge 1$; $P_m < 0$ on $[2 - \frac{4}{3m} + \frac{1}{m^2}, 2]$ for all $m \ge 4$; $P_m(2 - 1/m) < 0$ for all $m \ge 3$; root uniqueness on $(1, 2)$), boundary checks ($Q_2(3/2) = 0$, $P_3(5/3) = -42$, $D(3, 1/4) = -137/8$, $P_3(1/4) = -151/4$), and all nine exact integer upper bounds in Table~\ref{tab:records};
\item symbolic $\Q[u]$ inequalities and finite-range spot checks ($q = 3, \dots, 10$, odd $n = 3, \dots, 11$; $S_0$ failure $-2$ at $q = 2$) supplementing Proposition~\ref{prop:qudit};
\item exact $8 \times 8$ $\Q[i]$ Pauli tensor multiplication confirming all $25/25$ entries of $R_{\SWAP_{12}}$ and $25/25$ entries of $R_{\CYC_{123}}$;
\item exact primal two-copy LP tightness witnesses: exact quadratic-field $\Q(\sqrt{\Delta})$ verification of pure two-copy LP attainment for $n \in \{7, 9, \dots, 19\}$ and exact $\Q$ row-by-row verification of the archived general $n = 19, K = 121815$ LP relaxation witness \texttt{certs/\allowbreak general\_\allowbreak lp\_\allowbreak witness\_\allowbreak 19\_\allowbreak 121815\_\allowbreak 2.json};
\item all four exact rational $LDL^T$ certificates in \texttt{certs/} with strict unconditional $(n, K, \delta, \mathrm{pure})$ target binding, duplicate-free coverage of $\{(9, 109), (11, 449), (11, 448), (11, 447)\}$, strictly positive $\nu^T b_{\mathrm{eq}}$, $\lambda \ge 0$, all $440$ or $728$ $LDL^T$ pivots strictly positive, and exact $0/1$ stationarity on all $109$ or $192$ variables (accompanied by negative regression tests in \texttt{tests/test\_regression.py}).
\end{enumerate}


\end{document}